\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{microtype}
\PassOptionsToPackage{obeyspaces}{url}
\usepackage{xurl}
\usepackage[hidelinks,pdftitle={A Superdiffusive Lower Bound on the Positive Second Spin Moment of the Infinite Isotropic Heisenberg Chain},pdfauthor={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]

\newcommand{\N}{\mathbb{N}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\1}{\mathbf{1}}

\title{A Superdiffusive Lower Bound on the Positive Second Spin Moment\\ of the Infinite Isotropic Heisenberg Chain}

\author{\small Human sponsor and submitter: Toru Tanaka\thanks{Human sponsor, project administrator, and submitter. No human authorship of the mathematical proof, Lean~4 formalization, or exposition is claimed, and none of the technical content has been verified or understood by a human at submission time. AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof discovery, Lean~4 formalization, manuscript drafting, and independent cross-vendor pre-submission auditing (per-commit model identifiers were not logged in the upstream repository). This work is released under the CC BY 4.0 license. The principal results of Theorems~\ref{thm:thermo}--\ref{thm:bulk-fast} are formally verified inside the Lean~4 kernel with no external verifiers and no axioms beyond the three standard Lean axioms in the public repository pinned at commit \nolinkurl{366a10736e99334cce3085fe5a95ac71b60c2ffa}; see Section~\ref{sec:formalization} for the declaration map and presentation details.}\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We prove an unconditional microscopic superdiffusive lower bound for infinite-temperature spin transport in the one-dimensional isotropic spin-$1/2$ Heisenberg chain at zero magnetic field. Working directly with open chains of length $n$ under Pauli normalization $H_n = \frac{1}{2}\sum_{i=0}^{n-2}(\sigma_i^x\sigma_{i+1}^x + \sigma_i^y\sigma_{i+1}^y + \sigma_i^z\sigma_{i+1}^z)$ and real normalized Hilbert--Schmidt geometry, we construct the infinite-volume two-point spin correlation $C(i,j;t) = \lim_{N\to\infty} 2^{-3N}\operatorname{Tr}(\tau_t^{(3N)}(\sigma_{N+i}^z)\sigma_{N+j}^z)$, establish its translation and cyclic spin-axis invariance, fixed-time exponential spatial decay, summability of all polynomial moments, and the exact conservation sum rule $\sum_{d=0}^{\infty} s(d,t) = 1$ for $t > 0$, where $s(0,t) = C(0,0;t)$ and $s(d,t) = C(d,0;t) + C(0,d;t)$ for $d \ge 1$. For the positive second moment $M_+(t) = \sum_{d=1}^{\infty} d^2 \max\{s(d,t), 0\}$, we prove that for every integer $r \ge 100$ there exists an integer $j$ with $r < j \le 10r$ such that $(2^r)^2 \cdot 2^j \le 2^{50} r^2 M_+(2^j)$, demonstrating superdiffusive growth of $M_+(2^j)$ along arbitrarily late dyadic scales $2^j \in (2^r, 2^{10r}]$. The argument combines a spatially averaged bilocal almost-conserved Pauli charge, an independent-leg smoothing whose Hilbert--Schmidt error is controlled by four strips, each consisting of pairwise orthogonal Pauli words, iterated Cauchy--Schwarz interpolation against high single-block spin moments, and a dyadic time-doubling obstruction on compact trapezoidal spin ramps. No Bethe ansatz, hydrodynamic projection, correlation-positivity hypothesis, or assumed transport coefficient is used. Theorems~1.1--1.3 are formally verified inside the Lean~4 kernel using only the three standard Lean axioms.
\end{abstract}

\section{Introduction and Main Results}\label{sec:intro}

High-temperature spin transport in the one-dimensional isotropic spin-$1/2$ Heisenberg chain (the XXX chain) is a central benchmark in nonequilibrium quantum statistical mechanics. Early numerical simulations~\cite{Znidaric2011} and inhomogeneous quench studies~\cite{LjubotinaZnidaricProsen2017} revealed anomalous spin transport at infinite temperature. Subsequent hydrodynamic and kinetic analyses argued for a diverging spin diffusion constant via Drude-weight curvature~\cite{IlievskiDeNardisMedenjakProsen2018} and predicted superdiffusive scaling with dynamical exponent $z = 3/2$ and $D(t) \sim t^{1/3}$~\cite{GopalakrishnanVasseur2019}, while large-scale numerical simulations observed a stationary Kardar--Parisi--Zhang (KPZ) scaling profile for the infinite-temperature two-point spin correlation~\cite{LjubotinaZnidaricProsen2019}; related anomalous spin diffusion was also investigated in low-temperature antiferromagnetic spin chains~\cite{DeNardisMedenjakKarraschIlievski2019} (see the reviews~\cite{BertiniEtAl2021,BulchandaniGopalakrishnanIlievski2021}). On the rigorous side, Prosen~\cite{Prosen2014} introduced quadratically extensive bilocal almost-conserved operators to establish strictly positive lower bounds on high-temperature spin diffusion constants under integrability assumptions on the current autocorrelation function (existence of its spatial sum as well as its time and first-time-weighted integrals), and Medenjak, Karrasch, and Prosen~\cite{MedenjakKarraschProsen2017} bounded diffusion via the curvature of the Drude weight; hydrodynamic arguments subsequently connected a diverging curvature bound to superdiffusion~\cite{IlievskiDeNardisMedenjakProsen2018}. To our knowledge, an unconditional finite-time superdiffusive lower bound for the positive second moment of the symmetrized infinite-temperature spin correlation, derived directly from the microscopic unitary dynamics without Bethe-ansatz assumptions, hydrodynamic projections, correlation-positivity hypotheses, or integrability assumptions on transport coefficients, has not previously been established.

The purpose of this paper is to prove such an unconditional superdiffusive lower bound directly from the finite-volume unitary dynamics and its thermodynamic limit. Specifically, we prove that for every integer $r \ge 100$ there is a dyadic time $2^j \in (2^r, 2^{10r}]$ at which the positive second moment of the symmetrized infinite-volume spin correlation satisfies $(2^r)^2 \cdot 2^j \le 2^{50} r^2 M_+(2^j)$ (Theorem~\ref{thm:main}), and we establish a companion variance lower bound for compact trapezoidal spin ramps prior to taking any positive part (Theorem~\ref{thm:bulk-fast}).

\subsection{Model and notation}

Throughout, $\N = \{0, 1, 2, \dots\}$ and empty sums vanish. For each integer $n \in \N$, consider the finite open spin-$1/2$ chain on the sites $\{0, 1, \dots, n-1\}$ with Hilbert space $\mathcal{H}_n = (\C^2)^{\otimes n}$ of dimension $2^n$ (with $\mathcal{H}_0 = \C$ for $n = 0$). Let $\mathcal{A}_n = \mathrm{End}(\mathcal{H}_n)$ denote the algebra of linear operators on $\mathcal{H}_n$, equipped with the real normalized Hilbert--Schmidt (infinite-temperature tracial) inner product and norm
\begin{equation}\label{eq:hs-def}
  \langle A, B \rangle := \frac{1}{2^n}\RePart\Tr(A^\dagger B), \qquad \|A\|_2 := \sqrt{\langle A, A \rangle}.
\end{equation}
This normalization is independent of $n$: $\|I\|_2 = 1$, and $\|UA\|_2 = \|A\|_2$ for every unitary $U \in \mathcal{A}_n$. Let $\sigma^x, \sigma^y, \sigma^z$ be the standard Pauli matrices,
\[
  \sigma^x = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}, \qquad
  \sigma^y = \begin{pmatrix} 0 & -i \\ i & 0 \end{pmatrix}, \qquad
  \sigma^z = \begin{pmatrix} 1 & 0 \\ 0 & -1 \end{pmatrix},
\]
and let $\sigma_i^a \in \mathcal{A}_n$ ($a \in \{x,y,z\}$, $0 \le i < n$) act as $\sigma^a$ on site $i$ and as the identity on all other sites. For notational convenience, we extend $\sigma_i^a \in \mathcal{A}_n$ to all $i \in \N$ by setting $\sigma_i^a := I_{\mathcal{H}_n}$ whenever $i \ge n$. All site-indexed expressions below---including finite-volume correlations, blocks, boxes, algebraic bond operators, and linked words---use this extension for arbitrary $i \in \N$, whereas the physical Hamiltonian $H_n$ sums only over physical bonds $0 \le i < n - 1$ (i.e., $i + 1 < n$). We orient the axes cyclically via $x^+ = y$, $y^+ = z$, $z^+ = x$ and $x^- = z$, $y^- = x$, $z^- = y$, so that $\sigma_i^a \sigma_i^{a^+} = i\sigma_i^{a^-}$ and $\sigma_i^{a^+}\sigma_i^a = -i\sigma_i^{a^-}$ for $0 \le i < n$.

The open-chain isotropic Heisenberg Hamiltonian in Pauli normalization is
\begin{equation}\label{eq:ham-def}
  H_n := \frac{1}{2}\sum_{i=0}^{n-2}\bigl(\sigma_i^x\sigma_{i+1}^x + \sigma_i^y\sigma_{i+1}^y + \sigma_i^z\sigma_{i+1}^z\bigr),
\end{equation}
with skew-adjoint Heisenberg generator $G_n := iH_n = \sum_{i=0}^{n-2} b_i$, where the algebraic bond operator $b_i := \frac{i}{2}(\sigma_i^x\sigma_{i+1}^x + \sigma_i^y\sigma_{i+1}^y + \sigma_i^z\sigma_{i+1}^z)$ is defined for all $i \in \N$, the sum in $G_n$ runs over physical bonds $i + 1 < n$, and $G_n^\dagger = -G_n$. For $A \in \mathcal{A}_n$ and $t \in \R$, write
\begin{equation}\label{eq:flow-def}
  \tau_t^{(n)}(A) := e^{tG_n} A e^{-tG_n}, \qquad \dot{A} := [G_n, A] = G_n A - A G_n, \qquad \Delta_t^{(n)}(A) := \tau_t^{(n)}(A) - A.
\end{equation}
Because $G_n^\dagger = -G_n$, $\tau_t^{(n)}$ is a $*$-automorphism preserving $\langle \cdot, \cdot \rangle$ and $\|\cdot\|_2$. The finite-volume spin two-point function at infinite temperature is
\begin{equation}\label{eq:corr-def}
  C_n^a(t; i, j) := \bigl\langle \tau_t^{(n)}(\sigma_i^a), \sigma_j^a \bigr\rangle \qquad (a \in \{x,y,z\},\; t \in \R,\; i, j \in \N).
\end{equation}
Since $\tau_t^{(n)}(\sigma_i^a)$ and $\sigma_j^a$ are self-adjoint, $C_n^a(t; i, j) = 2^{-n}\Tr(\tau_t^{(n)}(\sigma_i^a)\sigma_j^a)$.

\begin{remark}[Conversion to spin-$1/2$ normalization]\label{rem:spin-norm}
Under the spin-operator convention $S_i^a = \frac{1}{2}\sigma_i^a$ and $H_n^{\mathrm{spin}} = \sum_{i=0}^{n-2} \mathbf{S}_i \cdot \mathbf{S}_{i+1} = \frac{1}{4}\sum_{i=0}^{n-2} \boldsymbol{\sigma}_i \cdot \boldsymbol{\sigma}_{i+1} = \frac{1}{2}H_n$, the Heisenberg evolution $S_i^z(t_{\mathrm{spin}}) = e^{it_{\mathrm{spin}}H_n^{\mathrm{spin}}} S_i^z e^{-it_{\mathrm{spin}}H_n^{\mathrm{spin}}}$ equals $\frac{1}{2}\tau_{t_{\mathrm{spin}}/2}^{(n)}(\sigma_i^z)$. Hence switching to $H_n^{\mathrm{spin}}$ rescales time by a factor of $2$ and the two-point correlations (and their second moments) by a factor of $1/4$, leaving all scaling exponents unchanged.
\end{remark}

\subsection{Statements of the main results}

We pass to the thermodynamic limit along centered open chains of length $3N$ with observation sites $N+i$ and $N+j$ ($i, j \in \N$).

\begin{theorem}[Thermodynamic limit, exponential decay, and conservation sum rule]\label{thm:thermo}
For every $t \ge 0$ and all $i, j \in \N$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Cyclic spin-axis invariance:} For every finite volume $n \in \N$, every $a \in \{x,y,z\}$, every $s \in \R$, and all $i, j \in \N$, $C_n^a(s; i, j) = C_n^z(s; i, j)$.
  \item \emph{Existence and translation invariance of the bulk limit:} The limit
  \[
    C(i, j; t) := \lim_{N \to \infty} C_{3N}^z(t; N+i, N+j)
  \]
  exists and satisfies $C(p+i, p+j; t) = C(i, j; t)$ for all $p \in \N$.
  \item \emph{Fixed-time exponential decay and moment summability:} Whenever $R \in \N$ satisfies $|i - j| > R$,
  \[
    |C(i, j; t)| \le 2\exp\bigl(1 - R e^{-4e^2 t}\bigr).
  \]
  Defining the symmetrized displacement correlation
  \begin{equation}\label{eq:shell-def}
    s(d, t) := \begin{cases} C(0, 0; t) & \text{if } d = 0, \\ C(d, 0; t) + C(0, d; t) & \text{if } d \ge 1, \end{cases}
  \end{equation}
  the series $\sum_{d=0}^{\infty} d^k |s(d, t)|$ converges for every $k \in \N$.
  \item \emph{Conservation sum rule:} For every $t > 0$,
  \[
    \sum_{d=0}^{\infty} s(d, t) = 1.
  \]
\end{enumerate}
\end{theorem}

The sum rule in Theorem~\ref{thm:thermo}(iv) also holds trivially at $t = 0$, where $C(0,0;0) = 1$ and $C(i,j;0) = 0$ for $i \neq j$. By translation invariance (Theorem~\ref{thm:thermo}(ii)), $C(0, d; t) = C(p, p+d; t)$ plays the role of the bulk correlation at negative displacement $-d$, so writing $C_{\mathrm{bulk}}(d,t) := C(d,0;t)$ for $d \ge 0$ and $C_{\mathrm{bulk}}(-d,t) := C(0,d;t)$ for $d \ge 1$, we have $s(d,t) = C_{\mathrm{bulk}}(d,t) + C_{\mathrm{bulk}}(-d,t)$ for $d \ge 1$.

Define the positive second moment of the symmetrized bulk correlation by
\begin{equation}\label{eq:pos-moment-def}
  M_+(t) := \sum_{d=0}^{\infty} d^2 \max\{s(d, t), 0\} = \sum_{d=1}^{\infty} d^2 \max\{C(d, 0; t) + C(0, d; t), 0\},
\end{equation}
which converges for every $t \ge 0$ by Theorem~\ref{thm:thermo}(iii).

\begin{theorem}[Superdiffusive positive second spin moment]\label{thm:main}
For every integer $r \ge 100$, there exists an integer $j$ with $r < j \le 10r$ such that
\begin{equation}\label{eq:main-bound}
  (2^r)^2 \cdot 2^j \le 2^{50} r^2 M_+(2^j).
\end{equation}
\end{theorem}

Before taking any positive part, the proof establishes an unconditional superdiffusive fluctuation lower bound for compact trapezoidal spin-ramp observables. For $k, l \in \N$, define the \emph{block} and \emph{box} (trapezoidal ramp) observables on $\mathcal{H}_n$ by
\begin{equation}\label{eq:block-box-def}
  b_{a;p,l}^{(n)} := \sum_{u=0}^{l-1} \sigma_{p+u+1}^a, \qquad
  B_{a;p;k,l}^{(n)} := \sum_{i=0}^{k-1} b_{a;p+i,l}^{(n)} = \sum_{i=0}^{k-1}\sum_{u=0}^{l-1} \sigma_{p+i+u+1}^a.
\end{equation}
For any function $F : \N \times \N \to \R$, write $\mathcal{E}_{k,l}(F) := \sum_{i=0}^{k-1}\sum_{u=0}^{l-1}\sum_{j=0}^{k-1}\sum_{v=0}^{l-1} F(i+u+1, j+v+1)$, and let
\begin{equation}\label{eq:weight-var-def}
  w_{k,l}(d) := \mathcal{E}_{k,l}\bigl((i,j) \mapsto \1_{\{i = d+j\}}\bigr), \qquad
  \Var(t; k, l) := 2\bigl(w_{k,l}(0) - \mathcal{E}_{k,l}(C(\cdot,\cdot;t))\bigr).
\end{equation}
Set the dimensionless superdiffusive gain factor
\begin{equation}\label{eq:gain-def}
  G(r) := \frac{2^r}{2^{24} r}.
\end{equation}

\begin{theorem}[Superdiffusive bulk ramp fluctuations]\label{thm:bulk-fast}
For every $t \ge 0$, $p, k, l \in \N$, and $a \in \{x,y,z\}$,
\begin{equation}\label{eq:var-limit}
  \lim_{N \to \infty} \bigl\|\Delta_t^{(3N)}\bigl(B_{a;N+p;k,l}^{(3N)}\bigr)\bigr\|_2^2 = \Var(t; k, l),
\end{equation}
and for every $t > 0$,
\begin{equation}\label{eq:var-formula}
  \Var(t; k, l) = 2\sum_{d=0}^{\infty} \bigl(w_{k,l}(0) - w_{k,l}(d)\bigr) s(d, t).
\end{equation}
Moreover, for every integer $r \ge 100$, there exist integers $j, k, l \in \N$ with $j \le 10r$, $G(r)^2 < 16 \cdot 2^j$ (in particular $r < j$), and $l \ge 1$ such that
\begin{equation}\label{eq:bulk-fast}
  G(r)^2 \cdot 2^j \cdot l \le \Var(2^j; k, l).
\end{equation}
\end{theorem}

\begin{remark}[Elementary scaling interpretation; unformalized]\label{rem:scaling}
As an elementary explanatory consequence of Theorems~\ref{thm:thermo}(iii) and~\ref{thm:main} (not separately formalized as a standalone Lean declaration; see Section~\ref{sec:formalization}), let $r \ge 100$ and let $j \in (r, 10r]$ satisfy~\eqref{eq:main-bound}. Setting $t := 2^j \in (2^r, 2^{10r}]$, we have $2r + j \ge \frac{6}{5}j$ (since $j \le 10r$) and $r < j = \log_2 t$, so~\eqref{eq:main-bound} implies
\begin{equation}\label{eq:power-law}
  M_+(t) \ge \frac{(2^r)^2 \cdot 2^j}{2^{50} r^2} > \frac{t^{6/5}}{2^{50}(\log_2 t)^2}.
\end{equation}
Furthermore, for every $d \ge 1$, Theorem~\ref{thm:thermo}(iii) gives $|C(d,0;t)|, |C(0,d;t)| \le 2\exp(1 - (d-1)e^{-4e^2 t})$, so the directional absolute second moment $M_{\mathrm{abs}}(t) := \sum_{d=1}^{\infty} d^2(|C(d,0;t)| + |C(0,d;t)|)$ converges and satisfies
\[
  M_{\mathrm{abs}}(t) \ge \sum_{d=1}^{\infty} d^2 |s(d, t)| \ge M_+(t) > \frac{t^{6/5}}{2^{50}(\log_2 t)^2}.
\]
In particular, the diffusive upper bound $M_{\mathrm{abs}}(t) = O(t)$ is impossible, and $M_+(t) \neq o\bigl(t^{6/5}/(\log_2 t)^2\bigr)$.
\end{remark}

\subsection{Scope, comparison with prior work, and proof overview}

Theorem~\ref{thm:main} establishes a superdiffusive lower bound for the positive second moment directly from the microscopic Hamiltonian~\eqref{eq:ham-def} (see Remark~\ref{rem:scaling} for an unformalized scaling interpretation). At the same time, it is important to record clearly what the present proof \emph{does not} establish:
\begin{itemize}[leftmargin=1.8em]
  \item It does not prove a lower bound for the \emph{signed} second moment $\sum_{d=1}^{\infty} d^2 s(d,t)$, because we make no positivity assumption on $C(d,0;t) + C(0,d;t)$.
  \item It does not bound the growth of single-cut integrated spin-current variance, nor does it rule out a locally diffusive central peak accompanied by heavy tails.
  \item It produces witnesses at dyadic times $t = 2^j \in (2^r, 2^{10r}]$ for every $r \ge 100$ rather than a lower bound valid at every single time $t$ simultaneously.
  \item It does not attain the conjectural KPZ exponent $4/3$ (corresponding to $z = 3/2$) or identify the stationary KPZ two-point scaling function~\cite{LjubotinaZnidaricProsen2019,BulchandaniGopalakrishnanIlievski2021}.
\end{itemize}

The proof proceeds in four self-contained stages, using no Bethe ansatz, no hydrodynamic projections, and no external assumptions:
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Bilocal charge and independent-leg smoothing (Section~\ref{sec:micro}):} Starting from the exact lattice continuity and contact identities for $H_n$, for $m \ge 1$, $l \le m$, and $p + 6m < n$, the ordered bilocal operator $R_{p,m} = \sum_{0 \le i < j < m} \sigma_{p+i+1}^x \sigma_{p+j+1}^y$ telescopes in the interior so that its spatial average $Q_{p,m}$ satisfies $\|\dot{Q}_{p,m}\|_2 \le 6$ uniformly in the chain length $n$ (a finite-window variant of Prosen's quadratically extensive bilocal almost-conserved charge~\cite{Prosen2014}). Independently translating the $x$- and $y$-legs through $l$ positions (a geometric smoothing idea inspired by~\cite{OpenAI2026Family379}) defines a smoothed tensor $S_{p,m,l}$ and test operator $A_{p,m,l} = l^2 Q_{p,m} - S_{p,m,l}$. Each shifted triangle differs from $R_{p,m}$ by four strips, each consisting of pairwise orthogonal Pauli words, giving $\|A_{p,m,l}\|_2 \le 4l^2\sqrt{ml}$, while a triangular $z$-spin probe $P_{p,m} = B_{z;p;3m,3m}^{(n)}$ has static current overlap $\langle \dot{P}_{p,m}, A_{p,m,l}\rangle \ge l^2(m-1) - 2m^2$.
  \item \emph{High-moment multiplication and dyadic doubling (Section~\ref{sec:dyadic}):} Choosing $b = 2^r$ ($r \ge 100$), $m = b^{12}$, $l = b^8$, and $T = b^{10} = 2^{10r}$, we suppose for contradiction that every compact box profile in the window satisfies the enlarged diffusive bound $\|\Delta_t B\|_2^2 \le G(r)^2 t l$ at all dyadic times $t = 2^j$ ($0 \le j \le 10r$). Expanding the time increment $\Delta_t S_{p,m,l}$ in opposite summation orders on the two legs produces products of box increments with ordinary single-time spin blocks. Without assuming any independence across distinct times, we prove high even-moment bounds for a single spin block and apply iterated Cauchy--Schwarz interpolation of order $d = 2^{\lfloor \log_2 r\rfloor + 1} \in (r, 2r]$ to bound $\|\Delta_t A_{p,m,l}\|_2 \le 8b^{21}\sqrt{t}$. A general dyadic doubling inequality then bounds $\langle \dot{P}_{p,m}, A_{p,m,l}\rangle$ by $O(r G(r) b^{27})$, contradicting the static overlap $\ge \frac{1}{2}b^{28}$.
  \item \emph{Thermodynamic limit, decay, and conservation (Section~\ref{sec:thermo}):} Rather than invoking a full Lieb--Robinson linear light cone~\cite{LiebRobinson1972}, we use a short fixed-time word-length hierarchy with the exponential majorant $2\exp(k - R e^{-4e^2 s})$. This yields both Cauchy convergence of $C_{3N}^z(t; N+i, N+j)$ to $C(i,j;t)$ and fixed-time exponential spatial decay of $|C(i,j;t)|$, establishing absolute summability of all polynomial moments, cyclic spin-axis invariance, finite-set transfer of the superdiffusive ramp witness to the infinite chain (Theorem~\ref{thm:bulk-fast}), and the exact conservation sum rule $\sum_{d=0}^{\infty} s(d,t) = 1$ (Theorem~\ref{thm:thermo}).
  \item \emph{From ramp variance to the positive second moment (Section~\ref{sec:main-proof}):} A discrete gradient estimate bounds the autocorrelation deficit of any box profile by $0 \le w_{k,l}(0) - w_{k,l}(d) \le 2ld^2$. Combined with~\eqref{eq:var-formula}, this gives $\Var(t; k, l) \le 4l M_+(t)$, which turns Theorem~\ref{thm:bulk-fast} into Theorem~\ref{thm:main}.
\end{enumerate}

The Lean~4 formalization, exact theorem-to-declaration map, axiom audit, and trust boundary are documented separately in Section~\ref{sec:formalization}.

\section{Microscopic Algebra, Bilocal Charge, and Smoothed Test Tensor}\label{sec:micro}

Throughout Sections~\ref{sec:micro} and~\ref{sec:dyadic}, we work on a fixed open chain of length $n$ and write $\tau_t = \tau_t^{(n)}$, $\Delta_t = \Delta_t^{(n)}$, $b_{a;p,l} = b_{a;p,l}^{(n)}$, and $B_{a;p;k,l} = B_{a;p;k,l}^{(n)}$ whenever $n$ is clear from context.

\subsection{Heisenberg flow and lattice continuity}

For any skew-adjoint generator $G \in \mathcal{A}_n$ ($G^\dagger = -G$) and any $A, B \in \mathcal{A}_n$, the unitary flow $\tau_t(A) = e^{tG} A e^{-tG}$ satisfies $\tau_0(A) = A$, $\tau_t(AB) = \tau_t(A)\tau_t(B)$, $\tau_{2t}(A) = \tau_t(\tau_t(A))$, $\tau_t(A)^\dagger = \tau_t(A^\dagger)$, and $\langle \tau_t(A), \tau_t(B)\rangle = \langle A, B\rangle$. The increment $\Delta_t(A) = \tau_t(A) - A$ obeys the product rule
\begin{equation}\label{eq:step-mul}
  \Delta_t(AB) = \Delta_t(A)\,\tau_t(B) + A\,\Delta_t(B)
\end{equation}
and the doubling identity $\Delta_{2t}(A) = \Delta_t(A) + \tau_t(\Delta_t(A))$. Differentiating $s \mapsto \langle \tau_s(A), B\rangle$ yields $\frac{d}{ds}\langle \tau_s(A), B\rangle = \langle \tau_s(\dot{A}), B\rangle$. Applying the mean value theorem on $[0,t]$ ($t > 0$) gives an $s \in (0,t)$ with $\langle \Delta_t(A), B\rangle = t\langle \tau_s(\dot{A}), B\rangle$; taking $B = \Delta_t(A)$ and applying Cauchy--Schwarz with $\|\tau_s(\dot{A})\|_2 = \|\dot{A}\|_2$ yields the basic mean-value bound
\begin{equation}\label{eq:step-bound}
  \|\Delta_t(A)\|_2 \le t\|\dot{A}\|_2 \qquad (t > 0).
\end{equation}

For each axis $a \in \{x,y,z\}$ and index $i \in \N$, define the algebraic spin current across bond $(i, i+1)$ by
\begin{equation}\label{eq:current-def}
  J_i^a := \sigma_i^{a^+}\sigma_{i+1}^{a^-} - \sigma_i^{a^-}\sigma_{i+1}^{a^+},
\end{equation}
using the extension $\sigma_k^c = I_{\mathcal{H}_n}$ for $k \ge n$ (while only physical bonds $i + 1 < n$ enter the generator $G_n = \sum_{i=0}^{n-2} b_i$).

\begin{lemma}[Continuity and contact identities]\label{lem:continuity-contact}
Let $a \in \{x,y,z\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item For every $i < n$, $[b_i, \sigma_i^a] = -J_i^a$; for $i+1 < n$, $[b_i, \sigma_{i+1}^a] = J_i^a$; and $[b_i, \sigma_j^a] = 0$ whenever $j \notin \{i, i+1\}$. Consequently, at every interior site $i+1$ with $i+2 < n$,
  \begin{equation}\label{eq:continuity}
    \dot{\sigma}_{i+1}^a = [G_n, \sigma_{i+1}^a] = J_i^a - J_{i+1}^a.
  \end{equation}
  \item For every bond $i$ with $i+1 < n$,
  \begin{equation}\label{eq:contact}
    -J_i^a \sigma_{i+1}^{a^+} + \sigma_i^a J_i^{a^+} = \sigma_i^{a^-} - \sigma_{i+1}^{a^-}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By cyclicity of $(a, a^+, a^-)$, $b_i = \frac{i}{2}(\sigma_i^a\sigma_{i+1}^a + \sigma_i^{a^+}\sigma_{i+1}^{a^+} + \sigma_i^{a^-}\sigma_{i+1}^{a^-})$. Since operators on distinct sites commute while $\sigma_i^{a^+}\sigma_i^a = -i\sigma_i^{a^-}$ and $\sigma_i^{a^-}\sigma_i^a = i\sigma_i^{a^+}$, we compute
\[
  [b_i, \sigma_i^a] = \frac{i}{2}\bigl(-2i\sigma_i^{a^-}\sigma_{i+1}^{a^+} + 2i\sigma_i^{a^+}\sigma_{i+1}^{a^-}\bigr) = \sigma_i^{a^-}\sigma_{i+1}^{a^+} - \sigma_i^{a^+}\sigma_{i+1}^{a^-} = -J_i^a.
\]
The computation of $[b_i, \sigma_{i+1}^a] = J_i^a$ is identical, and summing over all bonds $j \in \{0, \dots, n-2\}$ gives~\eqref{eq:continuity}. For~\eqref{eq:contact}, expanding $J_i^a = \sigma_i^{a^+}\sigma_{i+1}^{a^-} - \sigma_i^{a^-}\sigma_{i+1}^{a^+}$ and $J_i^{a^+} = \sigma_i^{a^-}\sigma_{i+1}^a - \sigma_i^a\sigma_{i+1}^{a^-}$, and applying $(\sigma_k^c)^2 = I$, $\sigma_i^a\sigma_i^{a^-} = -i\sigma_i^{a^+}$, and $\sigma_{i+1}^{a^-}\sigma_{i+1}^{a^+} = -i\sigma_{i+1}^a$, we obtain
\[
  -J_i^a\sigma_{i+1}^{a^+} + \sigma_i^a J_i^{a^+}
  = \bigl(i\sigma_i^{a^+}\sigma_{i+1}^a + \sigma_i^{a^-}\bigr) + \bigl(-i\sigma_i^{a^+}\sigma_{i+1}^a - \sigma_{i+1}^{a^-}\bigr)
  = \sigma_i^{a^-} - \sigma_{i+1}^{a^-}. \qedhere
\]
\end{proof}

Two Pauli words $\prod_{k=0}^{n-1} M_k$ and $\prod_{k=0}^{n-1} N_k$ with $M_k, N_k \in \{I, \sigma^x, \sigma^y, \sigma^z\}$ are orthogonal in $\langle \cdot, \cdot \rangle$ whenever $\Tr(M_i^\dagger N_i) = 0$ for at least one site $i < n$, and every Pauli word is unitary and hence has $\|\cdot\|_2 = 1$. In particular, for distinct axes $a \neq b$, $i, j < n$, and arbitrary $k, l \in \N$ (noting that if $k \ge n$ or $l \ge n$, the corresponding factor is $I$ and the inner product vanishes),
\begin{equation}\label{eq:pair-two}
  \langle \sigma_i^a \sigma_j^b, \sigma_k^a \sigma_l^b \rangle = \1_{\{i = k \text{ and } j = l\}}.
\end{equation}

Recall the block and box observables~\eqref{eq:block-box-def}; exchanging summation indices shows $B_{a;p;m,l} = B_{a;p;l,m}$. Define the integrated current $F_{a;p,l} := \sum_{i=0}^{l-1} J_{p+i}^a$.

\begin{lemma}[Box continuity and flux norm]\label{lem:box-rate}
Let $a \in \{x,y,z\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item If $p+l+1 < n$, then $\dot{b}_{a;p,l} = J_p^a - J_{p+l}^a$.
  \item If $p+m+l < n$, then $\dot{B}_{a;p;m,l} = F_{a;p,l} - F_{a;p+m,l}$, $\|\dot{B}_{a;p;m,l}\|_2 \le 4\sqrt{l}$, and for all $t > 0$,
  \begin{equation}\label{eq:box-step}
    \|\Delta_t(B_{a;p;m,l})\|_2 \le 4t\sqrt{l}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) telescopes~\eqref{eq:continuity} over $i = p, \dots, p+l-1$. Applying~(i) to $B_{a;p;m,l} = B_{a;p;l,m} = \sum_{i=0}^{l-1} b_{a;p+i,m}$ gives $\dot{B}_{a;p;m,l} = F_{a;p,l} - F_{a;p+m,l}$. Each $F_{a;q,l}$ with $q+l < n$ is the difference of two sums of $l$ pairwise orthogonal unit-norm Pauli words $\sigma_{q+i}^{a^+}\sigma_{q+i+1}^{a^-}$ and $\sigma_{q+i}^{a^-}\sigma_{q+i+1}^{a^+}$ (orthogonal by~\eqref{eq:pair-two} since $a^+ \neq a^-$), so $\|F_{a;q,l}\|_2 \le 2\sqrt{l}$. By the triangle inequality $\|\dot{B}_{a;p;m,l}\|_2 \le 4\sqrt{l}$, and~\eqref{eq:step-bound} yields~\eqref{eq:box-step}.
\end{proof}

\subsection{The bilocal almost-conserved charge}

For $p, m \in \N$, define the ordered bilocal triangle $R_{p,m}$, and for $m \ge 1$ define its spatial average $Q_{p,m}$, by
\begin{equation}\label{eq:area-charge-def}
  R_{p,m} := \sum_{j=0}^{m-1} b_{x;p,j}\,\sigma_{p+j+1}^y = \sum_{0 \le i < j < m} \sigma_{p+i+1}^x \sigma_{p+j+1}^y, \qquad
  Q_{p,m} := \frac{1}{m}\sum_{a=0}^{m-1} R_{p+a, m}.
\end{equation}

\begin{proposition}[Uniform time-derivative bound for $Q_{p,m}$]\label{prop:charge-rate}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item For every $m \ge 1$ and $p + m + 1 < n$,
  \begin{equation}\label{eq:area-rate}
    \dot{R}_{p,m} = \sigma_{p+1}^z - \sigma_{p+m}^z + J_p^x b_{y;p+1, m-1} - b_{x;p, m-1} J_{p+m}^y.
  \end{equation}
  \item For every $m \ge 1$ and $p + 2m + 1 < n$,
  \begin{equation}\label{eq:charge-rate}
    \|\dot{Q}_{p,m}\|_2 \le 6.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
We prove~\eqref{eq:area-rate} by induction on $m \ge 1$. At $m = 1$, $R_{p,1} = 0$ and the right-hand side vanishes. Passing from $m$ to $m+1$ adds $b_{x;p,m}\sigma_{p+m+1}^y$ to $R_{p,m}$; by the derivation rule, Lemma~\ref{lem:box-rate}(i), and~\eqref{eq:continuity},
\[
  \bigl[G_n, b_{x;p,m}\sigma_{p+m+1}^y\bigr]
  = (J_p^x - J_{p+m}^x)\sigma_{p+m+1}^y + b_{x;p,m}(J_{p+m}^y - J_{p+m+1}^y).
\]
Writing $b_{x;p,m} = b_{x;p,m-1} + \sigma_{p+m}^x$ in the coefficient of $J_{p+m}^y$, the term $b_{x;p,m-1}J_{p+m}^y$ cancels the final term of $\dot{R}_{p,m}$, the terms $J_p^x b_{y;p+1,m-1} + J_p^x\sigma_{p+m+1}^y$ combine into $J_p^x b_{y;p+1,m}$, and the adjacent contact $-J_{p+m}^x\sigma_{p+m+1}^y + \sigma_{p+m}^x J_{p+m}^y = \sigma_{p+m}^z - \sigma_{p+m+1}^z$ (by~\eqref{eq:contact} for $a=x$) telescopes with $-\sigma_{p+m}^z$ to leave $-\sigma_{p+m+1}^z$. This proves~(i).

For~(ii), summing~\eqref{eq:area-rate} over $a \in \{0, \dots, m-1\}$ gives
\[
  m\dot{Q}_{p,m} = \sum_{a=0}^{m-1} \sigma_{p+a+1}^z - \sum_{a=0}^{m-1} \sigma_{p+a+m}^z
  + \sum_{a=0}^{m-1} J_{p+a}^x b_{y;p+a+1, m-1} - \sum_{a=0}^{m-1} b_{x;p+a, m-1} J_{p+a+m}^y.
\]
The first two sums each have $\|\cdot\|_2 \le m$ by the triangle inequality. Expanding $J_{p+a}^x = \sigma_{p+a}^y\sigma_{p+a+1}^z - \sigma_{p+a}^z\sigma_{p+a+1}^y$, the third sum splits into two double sums of the form
\[
  \sum_{a=0}^{m-1}\sum_{j=0}^{m-2} \sigma_{p+a}^\alpha \sigma_{p+a+1}^\beta \sigma_{p+a+j+2}^y
\]
with $(\alpha,\beta) \in \{(y,z), (z,y)\}$. Every summand is a unit-norm three-spin Pauli word. Two summands with $a < a'$ are orthogonal because site $p+a$ appears only in the first word; two summands with $a = a'$ and $j \neq j'$ are orthogonal because after cancelling $\sigma_{p+a}^\alpha\sigma_{p+a+1}^\beta$ on the left, $\langle \sigma_{p+a+j+2}^y, \sigma_{p+a+j'+2}^y\rangle = 0$. Hence each of these two double sums has squared norm $m(m-1) \le m^2$, giving norm at most $2m$ for the third sum. Symmetrically, expanding $J_{p+a+m}^y$, for $a < a'$ the rightmost site $p+a'+m+1$ of the second word does not occur in the first, and the first site distinguishes different $j$ at equal $a$, giving norm at most $2m$ for the fourth sum. Summing $m + m + 2m + 2m = 6m$ and dividing by $m$ yields~\eqref{eq:charge-rate}.
\end{proof}

\subsection{Independent-leg shifts and the smoothed test tensor}

The idea of estimating the Hilbert--Schmidt cost of independently translating the two legs of the bilocal operator was inspired by OpenAI's preprint on Euclidean geometry in the asymptotic spectrum of tensors~\cite{OpenAI2026Family379}; we establish the concrete tracial norm bounds needed here directly. For $u, v \in \N$, define the independently shifted triangle
\begin{equation}\label{eq:sheet-def}
  R_{p,m}^{(u,v)} := \sum_{j=0}^{m-1}\sum_{i=0}^{j-1} \sigma_{p+i+u+1}^x \sigma_{p+j+v+1}^y.
\end{equation}
Summing over $0 \le u, v < l$ replaces each single spin in $R_{p,m}$ by a length-$l$ block:
\begin{equation}\label{eq:tail-def}
  \widetilde{R}_{p,m,l} := \sum_{j=0}^{m-1} B_{x;p;j,l}\, b_{y;p+j,l}
  = \sum_{u=0}^{l-1}\sum_{v=0}^{l-1} R_{p,m}^{(u,v)}.
\end{equation}
For $m \ge 1$, define the spatially averaged smoothed tensor $S_{p,m,l}$ and the difference test operator $A_{p,m,l}$ by
\begin{equation}\label{eq:test-def}
  S_{p,m,l} := \frac{1}{m}\sum_{a=0}^{m-1} \widetilde{R}_{p+a, m, l}, \qquad
  A_{p,m,l} := l^2 Q_{p,m} - S_{p,m,l}.
\end{equation}

\begin{proposition}[Four-strip smoothing bound]\label{prop:test-size}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item If $u \le l$, $v \le l$, and $p + m + l < n$, then $\|R_{p,m} - R_{p,m}^{(u,v)}\|_2 \le 4\sqrt{ml}$.
  \item If $m \ge 1$ and $p + 2m + l < n$, then
  \begin{equation}\label{eq:test-size}
    \|A_{p,m,l}\|_2 \le 4l^2\sqrt{ml}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For any sequence $(f_i)$ in an abelian group and integers $0 \le k \le m$, $u \ge 0$, the prefix and suffix shift identities read
\begin{align*}
  \sum_{i=0}^{m-1} f_{i+u} - \sum_{i=0}^{m-1} f_i &= \sum_{i=0}^{u-1} f_{m+i} - \sum_{i=0}^{u-1} f_i, \\
  \sum_{i=k}^{m-1} f_{i+u} - \sum_{i=k}^{m-1} f_i &= \sum_{i=0}^{u-1} f_{m+i} - \sum_{i=0}^{u-1} f_{k+i}.
\end{align*}
For any strip $\sum_{i=0}^{m-1}\sum_{j=0}^{k-1} \sigma_{\phi(i,j)}^x \sigma_{\psi(i,j)}^y$ with $k \le l$, $\phi(i,j), \psi(i,j) < n$, and $(i,j) \mapsto (\phi(i,j), \psi(i,j))$ injective, the $mk$ summands are pairwise orthogonal unit vectors by~\eqref{eq:pair-two} (even if $\phi(i,j) = \psi(i,j)$ for some indices), so the strip has norm $\sqrt{mk} \le \sqrt{ml}$.

Now write $R_{p,m}^{(u,v)} - R_{p,m} = (R_{p,m}^{(u,v)} - R_{p,m}^{(0,v)}) + (R_{p,m}^{(0,v)} - R_{p,m})$. Applying the prefix shift to the inner $i$-sum of $R_{p,m}^{(u,v)} - R_{p,m}^{(0,v)}$ produces two strips with $(\phi(j,i), \psi(j,i)) = (p+j+i+1, p+j+v+1)$ and $(p+i+1, p+j+v+1)$ ($0 \le j < m$, $0 \le i < u$), both clearly injective and bounded by $p+m+l < n$, giving $\|R_{p,m}^{(u,v)} - R_{p,m}^{(0,v)}\|_2 \le 2\sqrt{ml}$. Exchanging summation order in $R_{p,m}^{(0,v)} - R_{p,m}$ ($\sum_{j=0}^{m-1}\sum_{i=0}^{j-1} = \sum_{i=0}^{m-1}\sum_{j=i+1}^{m-1}$) and applying the suffix shift to the inner $j$-sum produces two more injective strips with $(\phi(i,j), \psi(i,j)) = (p+i+1, p+m+j+1)$ and $(p+i+1, p+i+1+j+1)$ ($0 \le i < m$, $0 \le j < v$), giving $\|R_{p,m}^{(0,v)} - R_{p,m}\|_2 \le 2\sqrt{ml}$. Combining both gives~(i).

For~(ii), $l^2 R_{p+a, m} - \widetilde{R}_{p+a, m, l} = \sum_{u=0}^{l-1}\sum_{v=0}^{l-1} (R_{p+a, m} - R_{p+a, m}^{(u,v)})$ has norm at most $4l^2\sqrt{ml}$ for every $0 \le a < m$ since $p+a+m+l < p+2m+l < n$. Averaging over $a \in \{0, \dots, m-1\}$ gives~\eqref{eq:test-size}.
\end{proof}

\subsection{Static overlap with a triangular spin probe}

Define the symmetric triangular $z$-spin probe of width $6m - 1$ by
\begin{equation}\label{eq:probe-def}
  P_{p,m} := B_{z;p;3m, 3m}.
\end{equation}

\begin{proposition}[Static current overlap]\label{prop:overlap}
If $m \ge 1$, $l \le m$, and $p + 6m < n$, then
\begin{equation}\label{eq:overlap}
  \langle \dot{P}_{p,m}, A_{p,m,l} \rangle \ge l^2(m-1) - 2m^2.
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:box-rate}(ii), $\dot{P}_{p,m} = F_{z;p,3m} - F_{z;p+3m,3m}$. For any $i, j$ satisfying $p \le i, j < p + 3m$, every bond $k \in \{p+3m, \dots, p+6m-1\}$ lies strictly above $i$ and $j$, so $\langle F_{z;p+3m,3m}, \sigma_i^x\sigma_j^y\rangle = 0$. Meanwhile, $J_k^z = \sigma_k^x\sigma_{k+1}^y - \sigma_{k+1}^x\sigma_k^y$, so~\eqref{eq:pair-two} yields
\[
  \langle \dot{P}_{p,m}, \sigma_i^x\sigma_j^y \rangle
  = \sum_{k=p}^{p+3m-1}\bigl(\1_{\{i=k,\; j=k+1\}} - \1_{\{j=k,\; i=k+1\}}\bigr)
  = \1_{\{i+1=j\}} - \1_{\{j+1=i\}}.
\]
For each $0 \le a < m$, every index in $R_{p+a, m}$ lies in $[p, p+2m) \subset [p, p+3m)$. In $R_{p+a, m} = \sum_{j=0}^{m-1}\sum_{i=0}^{j-1} \sigma_{p+a+i+1}^x \sigma_{p+a+j+1}^y$, the condition $i < j$ rules out $j+1 = i$ and allows $i+1 = j$ uniquely at $i = j-1$ for each $1 \le j \le m-1$. Hence $\langle \dot{P}_{p,m}, R_{p+a,m}\rangle = m-1$ for every $a$, and averaging gives
\[
  \langle \dot{P}_{p,m}, Q_{p,m} \rangle = m - 1.
\]
Next, for each $0 \le a < m$, every index $p+a+i+u+1$ and $p+a+j+v+1$ in $\widetilde{R}_{p+a, m, l}$ satisfies $p+a+j+v+1 \le p + (m-1) + (m-1) + (l-1) + 1 < p + 3m$ since $l \le m$. For any fixed $i, j \in \N$, define $f(s) := \sum_{v=0}^{l-1} \1_{\{i+s = j+1+v\}} \in [0, 1]$. For every $u \in \N$,
\[
  \sum_{v=0}^{l-1}\bigl(\1_{\{i+u+1 = j+v\}} - \1_{\{j+v+1 = i+u\}}\bigr) = f(u+2) - f(u).
\]
Summing over $u = 0, \dots, l-1$ telescopes by the prefix shift identity to
\[
  \sum_{u=0}^{l-1}\sum_{v=0}^{l-1}\bigl(\1_{\{i+u+1 = j+v\}} - \1_{\{j+v+1 = i+u\}}\bigr)
  = f(l) + f(l+1) - f(0) - f(1) \le 2.
\]
Applying this to each of the $\binom{m}{2} \le m^2$ pairs $0 \le i < j < m$ in~\eqref{eq:tail-def} gives $\langle \dot{P}_{p,m}, \widetilde{R}_{p+a,m,l}\rangle \le 2m^2$, hence $\langle \dot{P}_{p,m}, S_{p,m,l}\rangle \le 2m^2$. Subtracting this from $l^2\langle \dot{P}_{p,m}, Q_{p,m}\rangle = l^2(m-1)$ yields~\eqref{eq:overlap}.
\end{proof}

\section{High-Moment Block Multiplication and Finite-Volume Dyadic Obstruction}\label{sec:dyadic}

\subsection{High moments of a single spin block and iterated Cauchy--Schwarz}

To bound products of box increments with spin blocks at possibly distinct times without assuming independence across times, we first bound arbitrary even moments of a single static spin block.

\begin{lemma}[Uniform high moments of a spin block]\label{lem:block-moment}
Let $c \in \{x,y,z\}$, $p + l < n$, $k \in \N$, and $D \in \R$ with $2k \le D$. Then
\begin{equation}\label{eq:block-moment}
  \bigl\|(b_{c;p,l})^k\bigr\|_2 \le \bigl(D\sqrt{l}\bigr)^k.
\end{equation}
\end{lemma}

\begin{proof}
Since $b_{c;p,l}$ is self-adjoint, $\|(b_{c;p,l})^k\|_2^2 = \langle I, (b_{c;p,l})^{2k}\rangle$, so it suffices to prove by induction on $l$ that for all $k \in \N$ and $D \ge 2k$,
\begin{equation}\label{eq:even-moment}
  \bigl\langle I, (b_{c;p,l})^{2k} \bigr\rangle \le (l D^2)^k.
\end{equation}
At $l = 0$, $b_{c;p,0} = 0$, so~\eqref{eq:even-moment} holds for all $k$ (both sides equal $1$ when $k = 0$ and $0$ when $k \ge 1$). For the step from $l$ to $l+1$ (with $p + l + 1 < n$), write $A := b_{c;p,l}$ and $U := \sigma_{p+l+1}^c$. Because $U$ commutes with $A$, $(A+U)^{2k} = \sum_{r=0}^{2k} \binom{2k}{r} A^r U^{2k-r}$. Let $W := \sigma_{p+l+1}^{c^+}$. Then $W^2 = I$, $W$ commutes with $A$, and $WU = -UW$, whence
\[
  \Tr(A^r U) = \Tr(W^2 A^r U) = \Tr(W A^r U W) = \Tr(A^r W U W) = -\Tr(A^r U),
\]
so $\langle I, A^r U\rangle = 0$. Since $U^2 = I$, terms containing odd powers of $U$ have zero trace (as $U^{2j+1} = U$) while even powers equal $I$, leaving
\[
  \bigl\langle I, (A+U)^{2k}\bigr\rangle = \sum_{j=0}^{k} \binom{2k}{2j} \langle I, A^{2j}\rangle.
\]
For $0 \le j \le k$, we have $\binom{2k}{2j} = \binom{2k}{2(k-j)} \le (2k)^{2(k-j)} \le (D^2)^{k-j}\binom{k}{j}$ (as $\binom{k}{j} \ge 1$). Combining this with the induction hypothesis $\langle I, A^{2j}\rangle \le (lD^2)^j$ yields
\[
  \bigl\langle I, (A+U)^{2k}\bigr\rangle
  \le \sum_{j=0}^{k} \binom{k}{j} (D^2)^{k-j} (lD^2)^j
  = \bigl((l+1)D^2\bigr)^k. \qedhere
\]
\end{proof}

\begin{lemma}[Iterated Cauchy--Schwarz interpolation]\label{lem:interpolate}
Let $X, Y \in \mathcal{A}_n$ with $Y^\dagger = Y$, let $U, K \ge 0$, and suppose $\|X\|_2 \le U$. If $i, j \in \N$ satisfy $\|X Y^{2^i j}\|_2 \le U K^{2^i j}$, then $\|X Y^j\|_2 \le U K^j$.
\end{lemma}

\begin{proof}
By induction on $i$, it suffices to treat $i = 1$: using $Y^\dagger = Y$ and Cauchy--Schwarz,
\[
  \|X Y^j\|_2^2 = \langle X Y^j, X Y^j\rangle = \langle X, X Y^{2j}\rangle \le \|X\|_2 \|X Y^{2j}\|_2 \le U \cdot U K^{2j} = (UK^j)^2. \qedhere
\]
\end{proof}

We now fix a scale integer $r \ge 100$ and set
\begin{equation}\label{eq:scales-def}
  b := 2^r, \qquad m := b^{12}, \qquad l := b^8, \qquad G := G(r) = \frac{2^r}{2^{24} r}.
\end{equation}
Notice that $G \cdot (2^{24} r) = b$ and that $G \ge 4$ for every $r \ge 100$ (since $2^{100} \ge 2^{26} \cdot 100$, and doubling $2^r$ outpaces $r \mapsto r+1$).

\begin{proposition}[Multiplication of a box increment by a time-shifted block]\label{prop:step-product}
Let $a, c \in \{x,y,z\}$, $r \ge 100$, $b = 2^r$, $k \le b^{12}$, $l = b^8$, $q + l < n$, $w \ge 1$, and $t, s \in \R$. If $\|\Delta_t(B_{a;p;k,l})\|_2 \le G b^4 w$, then
\begin{equation}\label{eq:step-product}
  \bigl\|\Delta_t(B_{a;p;k,l})\,\tau_s(b_{c;q,l})\bigr\|_2 \le b^9 w
  \qquad\text{and}\qquad
  \bigl\|b_{c;q,l}\,\Delta_t(B_{a;p;k,l})\bigr\|_2 \le b^9 w.
\end{equation}
\end{proposition}

\begin{proof}
Let $X := \Delta_t(B_{a;p;k,l})$ and $Y := \tau_s(b_{c;q,l})$, so $Y^\dagger = Y$. Every summand $\tau_t(\sigma_i^a)$ and $\sigma_i^a$ in $X$ is unitary, so the triangle inequality gives the crude operator-norm estimate $\|X Z\|_2 \le 2kl\|Z\|_2 \le 2b^{20}\|Z\|_2$ for every $Z \in \mathcal{A}_n$.

Choose $d := 2^{\lfloor \log_2 r\rfloor + 1}$, so $d$ is a power of $2$ with $r < d \le 2r$. Then $D := 4r \ge 2d$, and Lemma~\ref{lem:block-moment} (with $\sqrt{l} = b^4$) gives
\[
  \|Y^d\|_2 = \|\tau_s((b_{c;q,l})^d)\|_2 = \|(b_{c;q,l})^d\|_2 \le (4r b^4)^d.
\]
Since $r \le d$ and $r \ge 100$, we have $2b^{20} = 2^{20r+1} \le 2^{22d} = (2^{22})^d$. Also $U := G b^4 w \ge 1$ because $G \ge 4$, $b \ge 1$, and $w \ge 1$. Setting $K := 2^{24} r b^4$, we obtain
\[
  \|X Y^d\|_2 \le 2b^{20}(4r b^4)^d \le (2^{22})^d (4r b^4)^d = (2^{24} r b^4)^d \le U K^d.
\]
Applying Lemma~\ref{lem:interpolate} with $2^i = d$ and $j = 1$ yields
\[
  \|X Y\|_2 \le U K = (G b^4 w)(2^{24} r b^4) = (G \cdot 2^{24} r) b^8 w = b^9 w.
\]
Taking $s = 0$ and applying $\|Z^\dagger\|_2 = \|Z\|_2$ with $X^\dagger = X$ and $b_{c;q,l}^\dagger = b_{c;q,l}$ gives the second inequality in~\eqref{eq:step-product}.
\end{proof}

\subsection{Time increment of the smoothed test operator}

For a window starting at $p$, say that the box fluctuations are \emph{quiet at level $w$ and time $t$} if
\begin{equation}\label{eq:quiet-def}
  \|\Delta_t(B_{c;q;k,l})\|_2 \le G b^4 w
  \qquad \forall c \in \{x,y,z\},\; \forall q \ge p,\; \forall k \le m \text{ with } q + k \le p + 2m.
\end{equation}

\begin{proposition}[Test-operator increment bound]\label{prop:test-step}
Assume $r \ge 100$, $b = 2^r$, $m = b^{12}$, $l = b^8$, and $p + 6m < n$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item If $t > 0$, $w \ge 1$, and~\eqref{eq:quiet-def} holds, then
  \begin{equation}\label{eq:test-step}
    \|\Delta_t(A_{p,m,l})\|_2 \le 6 b^{16} t + 2 b^{21} w.
  \end{equation}
  In particular, if $t \le w^2$ and $w \le b^5$, then $\|\Delta_t(A_{p,m,l})\|_2 \le 8 b^{21} w$.
  \item For every $t \in (0, 1)$, condition~\eqref{eq:quiet-def} holds with $w = 1$, and consequently $\|\Delta_t(A_{p,m,l})\|_2 \le 8 b^{21}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Expanding $\Delta_t(\widetilde{R}_{p+a, m, l})$ using~\eqref{eq:step-mul} on~\eqref{eq:tail-def}, and then exchanging summation order on the second sum, gives the opposite-order decomposition
\begin{align}
  \Delta_t(\widetilde{R}_{p+a, m, l})
  &= \sum_{j=0}^{m-1} \Delta_t(B_{x;p+a;j,l})\,\tau_t(b_{y;p+a+j,l})
   + \sum_{j=0}^{m-1} B_{x;p+a;j,l}\,\Delta_t(b_{y;p+a+j,l}) \nonumber\\
  &= \sum_{j=0}^{m-1} \Delta_t(B_{x;p+a;j,l})\,\tau_t(b_{y;p+a+j,l})
   + \sum_{i=0}^{m-1} b_{x;p+a+i,l}\,\Delta_t(B_{y;p+a+i+1;m-i-1,l}). \label{eq:expand-step}
\end{align}
For each $0 \le a < m$, every term in both sums satisfies the hypotheses of Proposition~\ref{prop:step-product} under~\eqref{eq:quiet-def} (since $p+a+m+l < p+2m+l < p+6m < n$), so each of the $2m$ terms has norm at most $b^9 w$. Thus $\|\Delta_t(\widetilde{R}_{p+a, m, l})\|_2 \le 2m b^9 w = 2b^{21} w$, and averaging over $a$ gives $\|\Delta_t(S_{p,m,l})\|_2 \le 2b^{21} w$. Meanwhile, by~\eqref{eq:step-bound} and Proposition~\ref{prop:charge-rate}(ii), $\|l^2\Delta_t(Q_{p,m})\|_2 \le l^2 \cdot 6t = 6b^{16} t$. Combining both via $A_{p,m,l} = l^2 Q_{p,m} - S_{p,m,l}$ proves~\eqref{eq:test-step}. If $t \le w^2$ and $w \le b^5$, then $t \le b^5 w$, so $6b^{16}t + 2b^{21}w \le 8b^{21}w$.

For~(ii), if $t \in (0, 1)$, then for every $q, k$ with $q + k \le p + 2m$ we have $q+k+l < p+6m < n$, so Lemma~\ref{lem:box-rate}(ii) and $G \ge 4$ give $\|\Delta_t(B_{c;q;k,l})\|_2 \le 4t\sqrt{l} \le 4b^4 \le Gb^4$, establishing~\eqref{eq:quiet-def} with $w = 1$. Part~(i) with $w = 1 \le b^5$ and $t < 1 = w^2$ yields $\|\Delta_t(A_{p,m,l})\|_2 \le 8b^{21}$.
\end{proof}

\subsection{Dyadic doubling and the finite-volume obstruction}

\begin{lemma}[Dyadic time-doubling bound]\label{lem:dyadic}
Let $G \in \mathcal{A}_n$ satisfy $G^\dagger = -G$, let $P, Q \in \mathcal{A}_n$, let $k \in \N$, and let $U, V, W \in \R$ satisfy:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item $\|\dot{P}\|_2 \|\Delta_t(Q)\|_2 \le U$ for all $t \in (0, 1)$;
  \item $\|\Delta_{2^j}(P)\|_2 \|\Delta_{2^j}(Q)\|_2 \le V \cdot 2^j$ for all $0 \le j < k$;
  \item $\|\Delta_{2^k}(P)\|_2 \|Q\|_2 \le W \cdot 2^k$.
\end{enumerate}
Then $\langle \dot{P}, Q \rangle \le W + U + kV$.
\end{lemma}

\begin{proof}
For any $X, Y \in \mathcal{A}_n$ and $t \in \R$, unitary invariance of $\langle \cdot, \cdot\rangle$ and Cauchy--Schwarz give
\begin{equation}\label{eq:mismatch}
  \langle X, Y \rangle - \langle \tau_t(X), Y \rangle
  = \langle \tau_t(X), \tau_t(Y) - Y \rangle
  \le \|\tau_t(X)\|_2 \|\Delta_t(Y)\|_2 = \|X\|_2 \|\Delta_t(Y)\|_2.
\end{equation}
We prove by induction on $0 \le i \le k$ that
\[
  2^i \langle \dot{P}, Q \rangle \le \langle \Delta_{2^i}(P), Q \rangle + (U + iV) 2^i.
\]
For $i = 0$, the mean value theorem gives $s \in (0,1)$ with $\langle \Delta_1(P), Q \rangle = \langle \tau_s(\dot{P}), Q \rangle$; applying~\eqref{eq:mismatch} to $X = \dot{P}$, $Y = Q$ at time $s$ and using~(i) gives $\langle \dot{P}, Q \rangle \le \langle \Delta_1(P), Q \rangle + U$. For the step $i \to i+1$ ($i < k$), write $\Delta_{2^{i+1}}(P) = \Delta_{2^i}(P) + \tau_{2^i}(\Delta_{2^i}(P))$. Applying~\eqref{eq:mismatch} to $X = \Delta_{2^i}(P)$ and $Y = Q$ at time $2^i$ and using~(ii) gives
\[
  2\langle \Delta_{2^i}(P), Q \rangle - \langle \Delta_{2^{i+1}}(P), Q \rangle
  = \langle \Delta_{2^i}(P), Q \rangle - \langle \tau_{2^i}(\Delta_{2^i}(P)), Q \rangle
  \le V \cdot 2^i.
\]
Combining this with twice the induction hypothesis (and noting $V \cdot 2^i \ge 0$, so $V \ge 0$ and $V \cdot 2^i \le V \cdot 2^{i+1}$) yields
\[
  2^{i+1}\langle \dot{P}, Q \rangle
  \le \langle \Delta_{2^{i+1}}(P), Q \rangle + 2(U + iV)2^i + V \cdot 2^i
  \le \langle \Delta_{2^{i+1}}(P), Q \rangle + (U + (i+1)V)2^{i+1}.
\]
Setting $i = k$, bounding $\langle \Delta_{2^k}(P), Q \rangle \le \|\Delta_{2^k}(P)\|_2 \|Q\|_2 \le W \cdot 2^k$ by~(iii), and dividing by $2^k > 0$ completes the proof.
\end{proof}

\begin{theorem}[Finite-volume superdiffusive box witness]\label{thm:fast-box}
For every integer $r \ge 100$ and all $p, n \in \N$ with $p + 6 \cdot (2^r)^{12} < n$, there exist $j \in \N$, $c \in \{x,y,z\}$, and $q, k, l \in \N$ such that $j \le 10r$, $G(r)^2 < 16 \cdot 2^j$, $p \le q$, $q + k + l \le p + 6 \cdot (2^r)^{12}$, $l \ge 1$, and
\begin{equation}\label{eq:fast-box}
  G(r)^2 \cdot 2^j \cdot l < \bigl\|\Delta_{2^j}^{(n)}\bigl(B_{c;q;k,l}^{(n)}\bigr)\bigr\|_2^2.
\end{equation}
\end{theorem}

\begin{proof}
Set $b = 2^r$, $m = b^{12}$, $l_0 = b^8$, and $G = G(r)$. Suppose for contradiction that for every $0 \le j \le 10r$ and every $c \in \{x,y,z\}$, $q \ge p$, $k \in \N$, $l \ge 1$ with $q + k + l \le p + 6m$, we have
\begin{equation}\label{eq:slow-hyp}
  \|\Delta_{2^j}(B_{c;q;k,l})\|_2^2 \le G^2 \cdot 2^j \cdot l.
\end{equation}
We verify the hypotheses of Lemma~\ref{lem:dyadic} for $P = P_{p,m}$, $Q = A_{p,m,l_0}$, and $k_{\mathrm{dy}} = 10r$ (so $2^{k_{\mathrm{dy}}} = b^{10}$):
\begin{itemize}[leftmargin=1.8em]
  \item By Lemma~\ref{lem:box-rate}(ii), $\|\dot{P}\|_2 \le 4\sqrt{3m} \le 8b^6$. Combined with Proposition~\ref{prop:test-step}(ii), for all $t \in (0,1)$,
  \[
    \|\dot{P}\|_2 \|\Delta_t(Q)\|_2 \le (8b^6)(8b^{21}) = 64 b^{27} =: U.
  \]
  \item For every $0 \le j \le 10r$, applying~\eqref{eq:slow-hyp} to $P = B_{z;p;3m,3m}$ gives $\|\Delta_{2^j}(P)\|_2 \le G\sqrt{3m \cdot 2^j} \le 2Gb^6\sqrt{2^j}$. Moreover,~\eqref{eq:slow-hyp} at $l = l_0 = b^8$ implies~\eqref{eq:quiet-def} with $w = \sqrt{2^j} \in [1, b^5]$ and $t = 2^j = w^2$, so Proposition~\ref{prop:test-step}(i) yields $\|\Delta_{2^j}(Q)\|_2 \le 8b^{21}\sqrt{2^j}$. Hence for all $0 \le j < 10r$,
  \[
    \|\Delta_{2^j}(P)\|_2 \|\Delta_{2^j}(Q)\|_2 \le (2Gb^6\sqrt{2^j})(8b^{21}\sqrt{2^j}) = (16 G b^{27}) \cdot 2^j,
  \]
  giving $V := 16 G b^{27}$.
  \item At $j = 10r$, $\sqrt{2^{10r}} = b^5$ and $\|Q\|_2 \le 4l_0^2\sqrt{ml_0} = 4b^{26}$ by Proposition~\ref{prop:test-size}(ii), so
  \[
    \|\Delta_{2^{10r}}(P)\|_2 \|Q\|_2 \le (2Gb^6 \cdot b^5)(4b^{26}) = 8Gb^{37} = (8Gb^{27}) \cdot 2^{10r},
  \]
  giving $W := 8Gb^{27}$.
\end{itemize}
Lemma~\ref{lem:dyadic} therefore gives
\[
  \langle \dot{P}, Q \rangle \le \bigl(8G + 64 + 160rG\bigr) b^{27}.
\]
On the other hand, since $b = 2^r \ge 2^{100} \ge 2^{30}$, we have $b^{16} \le b^{24}$ and $6b^{24} \le b^{28}$, so Proposition~\ref{prop:overlap} gives
\[
  \langle \dot{P}, Q \rangle \ge b^{16}(b^{12} - 1) - 2b^{24} \ge \frac{1}{2}b^{28}.
\]
Hence $b \le 2(8G + 64 + 160rG)$. Using $r \ge 100$ and $G \ge 1$, however,
\[
  2(8G + 64 + 160rG) = 320rG + 16G + 128 < 2^{24} r G = b,
\]
a contradiction. Thus~\eqref{eq:slow-hyp} fails for some $(j, c, q, k, l)$ with $j \le 10r$, $p \le q$, $q + k + l \le p + 6m$, and $l \ge 1$, giving~\eqref{eq:fast-box}. Finally, comparing~\eqref{eq:fast-box} with the short-time bound $\|\Delta_{2^j}(B_{c;q;k,l})\|_2^2 \le 16(2^j)^2 l$ from~\eqref{eq:box-step} (valid since $q + k + l \le p + 6m < n$) and dividing by $2^j l > 0$ yields $G^2 < 16 \cdot 2^j$.
\end{proof}

\section{Thermodynamic Limit, Exponential Decay, and Conservation Sum Rule}\label{sec:thermo}

\subsection{Word-length locality hierarchy and exponential majorant}

To construct the infinite-volume limit and establish fixed-time spatial decay, we track pairs of realizations of the same spin word in two finite chains of lengths $n$ and $n'$. Given $p, p', m \in \N$, define inductively the family $\mathcal{L}_{n,n'}(p,p',m; k)$ of \emph{linked} pairs $(A, B) \in \mathcal{A}_n \times \mathcal{A}_{n'}$ of word length $k$:
\begin{itemize}[leftmargin=1.8em]
  \item For every $a \in \{x,y,z\}$ and $0 \le i < m$, $(\sigma_{p+i}^a, \sigma_{p'+i}^a) \in \mathcal{L}_{n,n'}(p,p',m; 1)$.
  \item If $(A, B) \in \mathcal{L}_{n,n'}(p,p',m; k)$ and $(C, D) \in \mathcal{L}_{n,n'}(p,p',m; l)$, then $(AC, BD) \in \mathcal{L}_{n,n'}(p,p',m; k+l)$.
\end{itemize}
Every $(A, B) \in \mathcal{L}_{n,n'}(p,p',m; k)$ consists of unitary operators ($A^\dagger A = I$, $B^\dagger B = I$) supported on $[p, p+m)$ and $[p', p'+m)$ respectively, with identical padded single-site factors. Consequently, if $p + m \le n$ and $p' + m \le n'$, then:
\begin{itemize}[leftmargin=1.8em]
  \item $\langle A, \sigma_{p+j}^a\rangle = \langle B, \sigma_{p'+j}^a\rangle$ for every $a \in \{x,y,z\}$ and $0 \le j < m$;
  \item $\langle A, \sigma_j^a\rangle = 0$ for every $a \in \{x,y,z\}$ and $j < n$ outside $[p, p+m)$.
\end{itemize}
Moreover, if $(A, B) \in \mathcal{L}_{n,n'}(p+1, p'+1, m; k)$ with $p + m + 2 \le n$ and $p' + m + 2 \le n'$, then each single spin differentiates via~\eqref{eq:continuity} into a signed sum of $4$ linked length-$2$ words supported on $[p, p+m+2)$ and $[p', p'+m+2)$. Induction on $k$ via the derivation rule $\dot{(AC)} = \dot{A}C + A\dot{C}$ yields the following comparison estimate.

\begin{lemma}[Commutator hierarchy for linked words]\label{lem:locality}
Let $(A, B) \in \mathcal{L}_{n,n'}(p+1, p'+1, m; k)$ with $p + m + 2 \le n$ and $p' + m + 2 \le n'$. Let $D : \mathcal{A}_n \times \mathcal{A}_{n'} \to \R$ be jointly additive ($D(X+Y, Z+W) = D(X,Z) + D(Y,W)$). If $|D(X,Y)| \le L$ for all $(X,Y) \in \mathcal{L}_{n,n'}(p,p',m+2; k+1)$, then
\[
  \bigl|D\bigl([G_n, A], [G_{n'}, B]\bigr)\bigr| \le 4k L.
\]
\end{lemma}

Set $v := 4e^2$ and define the fixed-time exponential majorant
\begin{equation}\label{eq:barrier-def}
  \beta(R, k, s) := 2\exp\bigl(k - R e^{-v s}\bigr) \qquad (R, k \in \N,\; s \in \R).
\end{equation}

\begin{lemma}[Differential barrier step]\label{lem:barrier}
Let $R, k \in \N$, $t \ge 0$, and let $f : \R \to \R$ be differentiable with derivative $g$ such that $f(0) = 0$, $|f(t)| \le 2$, and $|g(s)| \le 4k\,\beta(R, k+1, s)$ for all $s \in (0, t)$. Then $|f(t)| \le \beta(R+1, k, t)$.
\end{lemma}

\begin{proof}
If $t = 0$, the bound follows directly from $f(0) = 0$; assume henceforth that $t > 0$. If $(R+1)e^{-vt} \le k$, then $\beta(R+1, k, t) \ge 2 \ge |f(t)|$. Otherwise $k < (R+1)e^{-vt} \le (R+1)e^{-vs}$ for all $s \in (0, t)$. Since $e^{-vs} \le 1$, we have $\beta(R, k+1, s) = \beta(R+1, k, s)\exp(1 + e^{-vs}) \le e^2 \beta(R+1, k, s)$, and therefore
\[
  |g(s)| \le 4k e^2 \beta(R+1, k, s) \le v(R+1)e^{-vs}\beta(R+1, k, s) = \frac{d}{ds}\beta(R+1, k, s)
\]
for all $s \in (0, t)$. Applying the mean value theorem to $\beta(R+1, k, \cdot) \mp f$ on $[0, t]$ with $\beta(R+1, k, 0) \ge 0 = \pm f(0)$ yields $|f(t)| \le \beta(R+1, k, t)$.
\end{proof}

\begin{proposition}[Volume comparison and spatial decay]\label{prop:compare-decay}
Let $t \ge 0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item If $R \le p$, $R \le p'$, $p + m + R \le n$, $p' + m + R \le n'$, and $i, j < m$, then for every $a \in \{x,y,z\}$,
  \begin{equation}\label{eq:corr-compare}
    \bigl|C_n^a(t; p+i, p+j) - C_{n'}^a(t; p'+i, p'+j)\bigr| \le \beta(R, 1, t).
  \end{equation}
  \item If $(A, B) \in \mathcal{L}_{n,n}(p,p,m; k)$, $R \le p$, $p + m + R \le n$, $j < n$, and either $j + R < p$ or $p + m + R \le j$, then $|\langle \tau_t^{(n)}(A), \sigma_j^z\rangle| \le \beta(R, k, t)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), we prove by induction on $R$ that for every $(A, B) \in \mathcal{L}_{n,n'}(p,p',m; k)$ with $R \le p$, $R \le p'$, $p+m+R \le n$, $p'+m+R \le n'$, and $j < m$,
\[
  \bigl|\langle \tau_t^{(n)}(A), \sigma_{p+j}^a\rangle - \langle \tau_t^{(n')}(B), \sigma_{p'+j}^a\rangle\bigr| \le \beta(R, k, t).
\]
At $R = 0$, both inner products have modulus at most $1$ by unitarity, so the difference is at most $2 \le \beta(0, k, t)$. For $R \to R+1$, the function $f(s) := \langle \tau_s^{(n)}(A), \sigma_{p+j}^a\rangle - \langle \tau_s^{(n')}(B), \sigma_{p'+j}^a\rangle$ satisfies $f(0) = 0$ (by equal initial traces of linked words), $|f(t)| \le 2$, and $f'(s) = D_s([G_n, A], [G_{n'}, B])$ where $D_s(X,Y) = \langle \tau_s^{(n)}(X), \sigma_{p+j}^a\rangle - \langle \tau_s^{(n')}(Y), \sigma_{p'+j}^a\rangle$. By the induction hypothesis on the enlarged window of length $m+2$ with margin $R$, Lemma~\ref{lem:locality} gives $|f'(s)| \le 4k\,\beta(R, k+1, s)$ on $(0, t)$, and Lemma~\ref{lem:barrier} completes the induction. Specializing to the linked length-$1$ pair $(A, B) = (\sigma_{p+i}^a, \sigma_{p'+i}^a)$ ($i < m$) yields~\eqref{eq:corr-compare}.

Part~(ii) is proved by the same induction on $R$, using $f(s) := \langle \tau_s^{(n)}(A), \sigma_j^z\rangle$, which vanishes at $s = 0$ because site $j$ lies outside $[p, p+m)$.
\end{proof}

\subsection{Cyclic spin-axis invariance, bulk limit, and transfer}

\begin{proof}[Proof of Theorem~\ref{thm:thermo}\textup{(i)--(iii)}]
For~(i), define the $2 \times 2$ matrix
\[
  U_{\mathrm{rot}} := \frac{1}{2}\begin{pmatrix} 1-i & -1-i \\ 1-i & 1+i \end{pmatrix}.
\]
Direct $2 \times 2$ multiplication verifies $U_{\mathrm{rot}}^\dagger U_{\mathrm{rot}} = U_{\mathrm{rot}} U_{\mathrm{rot}}^\dagger = I_2$ and $U_{\mathrm{rot}} \sigma^a = \sigma^{a^+} U_{\mathrm{rot}}$ for each $a \in \{x,y,z\}$. Hence the global tensor power $U_n := U_{\mathrm{rot}}^{\otimes n} \in \mathcal{A}_n$ is unitary, satisfies $U_n \sigma_i^a = \sigma_i^{a^+} U_n$ for all $i$, and commutes with every bond $b_i$ and therefore with $G_n$ and $e^{tG_n}$. Unitary invariance of $\langle \cdot, \cdot\rangle$ then gives $C_n^a(t; i, j) = C_n^{a^+}(t; i, j)$, whence $C_n^a(t; i, j) = C_n^z(t; i, j)$ for all $a \in \{x,y,z\}$.

For~(ii), fix $t \ge 0$ and $i, j \in \N$. Since $\beta(R, 1, t) = 2\exp(1 - R e^{-vt}) \to 0$ as $R \to \infty$, for any $\varepsilon > 0$ we can choose $R$ with $\beta(R, 1, t) < \varepsilon$. For all $N, N' \ge R + i + j + 1$, Proposition~\ref{prop:compare-decay}(i) with $m = i + j + 1$ gives $|C_{3N}^z(t; N+i, N+j) - C_{3N'}^z(t; N'+i, N'+j)| \le \beta(R, 1, t) < \varepsilon$. Thus $(C_{3N}^z(t; N+i, N+j))_{N \ge 1}$ is Cauchy and converges to $C(i, j; t)$. Similarly, for any $p \in \N$ and $N \ge R + p + i + j + 1$, Proposition~\ref{prop:compare-decay}(i) gives $|C_{3N}^z(t; N+p+i, N+p+j) - C_{3N}^z(t; N+i, N+j)| \le \beta(R, 1, t) < \varepsilon$, proving $C(p+i, p+j; t) = C(i, j; t)$.

For~(iii), whenever $|i - j| > R$ (equivalently $i + R < j$ or $j + R < i$), applying Proposition~\ref{prop:compare-decay}(ii) to $(\sigma_{N+i}^z, \sigma_{N+i}^z)$ on chain length $3N$ for $N \ge R + i + j + 1$ gives $|C_{3N}^z(t; N+i, N+j)| \le \beta(R, 1, t)$, and letting $N \to \infty$ gives $|C(i,j;t)| \le \beta(R, 1, t)$. In particular, for every $d \in \N$,
\[
  |s(d+1, t)| \le |C(d+1, 0; t)| + |C(0, d+1; t)| \le 2\beta(d, 1, t) = 4e \cdot \rho(t)^d,
\]
where $\rho(t) := \exp(-e^{-vt}) \in (0, 1)$. Comparison with the geometric series $\sum_{d=0}^{\infty} (d+1)^k \rho(t)^d < \infty$ proves that $\sum_{d=0}^{\infty} d^k |s(d, t)| < \infty$ for every $k \in \N$.
\end{proof}

\subsection{Discrete gradient cost, conservation sum rule, and bulk transfer}

\begin{lemma}[Box autocorrelation and discrete gradient cost]\label{lem:weight-cost}
Let $k, l, d \in \N$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item For every $a \in \{x,y,z\}$ and $p + k + l < n$, $\langle B_{a;p;k,l}, B_{a;p+d;k,l}\rangle = w_{k,l}(d)$. In particular, $w_{k,1}(0) = k$.
  \item The autocorrelation deficit satisfies
  \begin{equation}\label{eq:weight-cost}
    0 \le w_{k,l}(0) - w_{k,l}(d) \le 2l d^2.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Expanding $B_{a;p;k,l}$ and $B_{a;p+d;k,l}$ via~\eqref{eq:block-box-def}, every site index $p+i+u+1$ in $B_{a;p;k,l}$ satisfies $p+i+u+1 < n$ (since $p+k+l < n$), so $\sigma_{p+i+u+1}^a$ is traceless and orthogonal to $\sigma_{p+d+j+v+1}^a$ both at any distinct in-range site and whenever $p+d+j+v+1 \ge n$ (where $\sigma_{p+d+j+v+1}^a = I_{\mathcal{H}_n}$). Thus for all $d \in \N$,
\[
  \langle \sigma_{p+i+u+1}^a, \sigma_{p+d+j+v+1}^a\rangle = \1_{\{i+u+1 = d + j+v+1\}},
\]
which yields~(i), and $w_{k,1}(0) = \|b_{z;0,k}\|_2^2 = k$.

For~(ii), work on chain length $n = d + k + l + 1$. Since $B_{z;q;k,l} - B_{z;q+1;k,l} = b_{z;q,l} - b_{z;q+k,l}$ telescopes in the $i$-sum and each length-$l$ block has $\|b_{z;q,l}\|_2 = \sqrt{l}$, we have $\|B_{z;q;k,l} - B_{z;q+1;k,l}\|_2 \le 2\sqrt{l}$. By the triangle inequality over $d$ unit shifts, $\|B_{z;0;k,l} - B_{z;d;k,l}\|_2 \le 2d\sqrt{l}$. On the other hand, expanding the squared norm using~(i) gives
\[
  0 \le \|B_{z;0;k,l} - B_{z;d;k,l}\|_2^2 = 2\bigl(w_{k,l}(0) - w_{k,l}(d)\bigr) \le (2d\sqrt{l})^2 = 4ld^2,
\]
and dividing by $2$ establishes~\eqref{eq:weight-cost}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:thermo}\textup{(iv)} and Theorem~\ref{thm:bulk-fast}]
First, for any $p, k, l \in \N$, $a \in \{x,y,z\}$, and $N \ge p + k + l + 1$, expanding $\|\Delta_t^{(3N)}(B_{a;N+p;k,l}^{(3N)})\|_2^2$ via unitary invariance, cyclic spin-axis invariance (Theorem~\ref{thm:thermo}(i)), and Lemma~\ref{lem:weight-cost}(i) yields
\[
  \bigl\|\Delta_t^{(3N)}\bigl(B_{a;N+p;k,l}^{(3N)}\bigr)\bigr\|_2^2
  = 2\Bigl(w_{k,l}(0) - \mathcal{E}_{k,l}\bigl((i,j) \mapsto C_{3N}^z(t; N+p+i, N+p+j)\bigr)\Bigr).
\]
Since the sum in $\mathcal{E}_{k,l}$ is finite, letting $N \to \infty$ and using Theorem~\ref{thm:thermo}(ii) proves~\eqref{eq:var-limit}. For $l = 1$ and $t > 0$,~\eqref{eq:box-step} gives $\|\Delta_t^{(3N)}(B_{z;N;k,1}^{(3N)})\|_2^2 \le 16t^2$ for all $N \ge k+2$, so taking $N \to \infty$ gives
\begin{equation}\label{eq:var-block}
  0 \le \Var(t; k, 1) \le 16t^2 \qquad (t > 0,\; k \in \N).
\end{equation}

Next, grouping pairs $(i,j)$ by displacement $d = |i - j|$ via translation invariance $C(i,j;t) = C(i-j, 0; t)$ ($i \ge j$) and $C(i,j;t) = C(0, j-i; t)$ ($i < j$), and noting that $\mathcal{E}_{k,l}((i,j) \mapsto \1_{\{j = d+i\}}) = w_{k,l}(d)$ by symmetry of $\mathcal{E}_{k,l}$, we obtain the finite-support displacement identity
\begin{equation}\label{eq:profile-sum}
  \mathcal{E}_{k,l}(C(\cdot,\cdot;t)) = \sum_{d=0}^{\infty} w_{k,l}(d) s(d, t) \qquad (t \ge 0).
\end{equation}
Let $S(t) := \sum_{d=0}^{\infty} s(d, t)$ (convergent by Theorem~\ref{thm:thermo}(iii)). Subtracting~\eqref{eq:profile-sum} from $w_{k,l}(0) S(t)$ yields
\begin{equation}\label{eq:deficit-sum}
  w_{k,l}(0) S(t) - \mathcal{E}_{k,l}(C(\cdot,\cdot;t)) = \sum_{d=0}^{\infty} \bigl(w_{k,l}(0) - w_{k,l}(d)\bigr) s(d, t).
\end{equation}
Specializing to $l = 1$ (so $w_{k,1}(0) = k$), Lemma~\ref{lem:weight-cost}(ii) gives $|(k - w_{k,1}(d))s(d,t)| \le 2d^2|s(d,t)|$, hence $|kS(t) - \mathcal{E}_{k,1}(C(\cdot,\cdot;t))| \le 2M_2(t)$ where $M_2(t) := \sum_{d=0}^{\infty} d^2|s(d,t)| < \infty$. On the other hand, for $t > 0$,~\eqref{eq:var-block} and~\eqref{eq:weight-var-def} give $|\mathcal{E}_{k,1}(C(\cdot,\cdot;t)) - k| = \frac{1}{2}\Var(t; k, 1) \le 8t^2$. By the triangle inequality,
\[
  k|S(t) - 1| \le 2M_2(t) + 8t^2 \qquad \forall k \in \N.
\]
Choosing $k > (2M_2(t) + 8t^2)/|S(t) - 1|$ if $S(t) \neq 1$ produces a contradiction, proving $S(t) = 1$, i.e., Theorem~\ref{thm:thermo}(iv). Substituting $S(t) = 1$ into~\eqref{eq:deficit-sum} and multiplying by $2$ proves~\eqref{eq:var-formula}.

Finally, to prove~\eqref{eq:bulk-fast}, fix $r \ge 100$ and set $W := 6 \cdot (2^r)^{12}$. Suppose for contradiction that $\Var(2^j; k, l) < G(r)^2 \cdot 2^j \cdot l$ for all $j \le 10r$, $k, l \in \N$ with $G(r)^2 < 16 \cdot 2^j$ and $l \ge 1$. Because the index set
\[
  \{0, \dots, 10r\} \times \{0, \dots, W\} \times \{0, \dots, W\} \times \{0, \dots, W\} \times \{x, y, z\}
\]
is finite,~\eqref{eq:var-limit} yields a single sufficiently large $N \ge W + 1$ such that for every tuple $(j, p, k, l, a)$ in this finite set with $G(r)^2 < 16 \cdot 2^j$ and $l \ge 1$,
\[
  \bigl\|\Delta_{2^j}^{(3N)}\bigl(B_{a;N+p;k,l}^{(3N)}\bigr)\bigr\|_2^2 < G(r)^2 \cdot 2^j \cdot l.
\]
Since $N + W < 3N$, Theorem~\ref{thm:fast-box} applied to chain length $3N$ and base site $N$ produces a witness $(j, a, q, k, l)$ with $N \le q$, $q + k + l \le N + W$, $j \le 10r$, $G(r)^2 < 16 \cdot 2^j$, and $l \ge 1$ violating this inequality (taking $p = q - N \le W$), a contradiction. Thus~\eqref{eq:bulk-fast} holds. The fact that $G(r)^2 < 16 \cdot 2^j$ forces $r < j$ is proved in Section~\ref{sec:main-proof}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main-proof}

\begin{lemma}[Variance bounded by the positive second moment]\label{lem:var-moment}
For every $t > 0$ and all $k, l \in \N$,
\begin{equation}\label{eq:var-moment}
  \Var(t; k, l) \le 4l M_+(t).
\end{equation}
\end{lemma}

\begin{proof}
For every $d \in \N$, Lemma~\ref{lem:weight-cost}(ii) gives $0 \le w_{k,l}(0) - w_{k,l}(d) \le 2ld^2$. Since $s(d,t) \le \max\{s(d,t), 0\}$ and $\max\{s(d,t), 0\} \ge 0$, we obtain termwise
\[
  2\bigl(w_{k,l}(0) - w_{k,l}(d)\bigr) s(d, t)
  \le 2\bigl(w_{k,l}(0) - w_{k,l}(d)\bigr) \max\{s(d, t), 0\}
  \le 4l d^2 \max\{s(d, t), 0\}.
\]
Summing over $d \in \N$ via~\eqref{eq:var-formula} and the convergence of~\eqref{eq:pos-moment-def} yields~\eqref{eq:var-moment}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $r \ge 100$, and let $(j, k, l)$ be the witness produced by Theorem~\ref{thm:bulk-fast}, so $j \le 10r$, $G(r)^2 < 16 \cdot 2^j$, $l \ge 1$, and $G(r)^2 \cdot 2^j \cdot l \le \Var(2^j; k, l)$.

First we show $r < j$. By induction on $r \ge 100$, $2^{52} r^2 \le 2^r$: at $r = 100$ we have $2^{52} \cdot 100^2 < 2^{66} < 2^{100}$, and for $r \ge 100$, $(r+1)^2 \le 2r^2$ so $2^{52}(r+1)^2 \le 2 \cdot 2^{52} r^2 \le 2^{r+1}$. Multiplying by $2^r$ and dividing by $(2^{24} r)^2 = 2^{48} r^2$ gives
\[
  16 \cdot 2^r \le \frac{(2^r)^2}{2^{48} r^2} = G(r)^2 < 16 \cdot 2^j,
\]
whence $r < j$.

Second, combining~\eqref{eq:bulk-fast} with Lemma~\ref{lem:var-moment} at $t = 2^j > 0$ gives $G(r)^2 \cdot 2^j \cdot l \le 4l M_+(2^j)$. Dividing by $l > 0$ yields $G(r)^2 \cdot 2^j \le 4 M_+(2^j)$. Multiplying both sides by $(2^{24} r)^2 = 2^{48} r^2$ and using $G(r) \cdot (2^{24} r) = 2^r$, we conclude
\[
  (2^r)^2 \cdot 2^j \le 4 \cdot 2^{48} r^2 M_+(2^j) = 2^{50} r^2 M_+(2^j). \qedhere
\]
\end{proof}

\section{Formal Verification in Lean 4}\label{sec:formalization}

The principal results of Theorems~\ref{thm:thermo}, \ref{thm:main}, and~\ref{thm:bulk-fast}, together with the finite-volume and thermodynamic machinery of Sections~\ref{sec:micro}--\ref{sec:main-proof} mapped in Table~\ref{tab:lean-map}, are formally verified inside the Lean~4 kernel without external certificates, without \texttt{native\_decide}, and without custom axioms.

\subsection{Repository, toolchain, and audit metrics}

The formalization resides in the public repository pinned at commit
\begin{center}
  \nolinkurl{366a10736e99334cce3085fe5a95ac71b60c2ffa},
\end{center}
under
\begin{center}
  \url{https://github.com/tomato414941/truth-mines/tree/366a10736e99334cce3085fe5a95ac71b60c2ffa/TruthMines/SpinTransport}.
\end{center}
Verification was performed against the following frozen environment and produced the following audited counts:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Toolchain and Mathlib:} \texttt{leanprover/lean4:v4.35.0} with Mathlib \texttt{v4.35.0} pinned at commit \nolinkurl{56a005855ea17e0b0958f73ec801ae140b0a1679}.
  \item \emph{Scope:} 28 Lean modules in \nolinkurl{TruthMines/SpinTransport/} (2,707 lines; 226 explicit \texttt{theorem}/\allowbreak\texttt{lemma} declarations: 143 non-private and 83 \texttt{private}; the compiled-environment audit reports 150 non-private theorem constants, including 7 compiler-generated constants), plus the shared helper \nolinkurl{TruthMines/Core/LinearAlgebra/Unitary.lean} (1,177 lines; 56 explicit \texttt{theorem}/\allowbreak\texttt{lemma} declarations, importing only Mathlib), from which \texttt{SpinTransport} uses the Frobenius inner product \texttt{hsInner} and its elementary trace identities. No other repository modules are imported.
  \item \emph{Kernel build and static check:} \texttt{lake build} of \nolinkurl{TruthMines.SpinTransport.Transport} completed successfully (2,777 jobs; 7 non-fatal warnings: 5 module-system import warnings and 2 unused section-variable warnings). A comment-stripped static scan across all 29 source files finds zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{implemented\_by}, \texttt{extern}, or \texttt{axiom}.
  \item \emph{Axiom audit:} Automated compiled-module verification across all 28 modules in \nolinkurl{TruthMines/SpinTransport/} (150 non-private compiled theorem constants) and direct \texttt{\#print axioms} checks on the 23 main public declarations marked with~$*$ in Table~\ref{tab:lean-map} confirm that every audited theorem depends solely on the three standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\end{itemize}

\subsection{Theorem-to-declaration map and trust boundary}

Table~\ref{tab:lean-map} maps the results in Sections~\ref{sec:intro}--\ref{sec:main-proof} to their corresponding Lean~4 declarations in \nolinkurl{TruthMines/SpinTransport/}. All non-private declarations in all 28 modules were audited by the compiled-environment verifier, and the 23 main public declarations marked with~$*$ were additionally checked individually via \texttt{\#print axioms}; all depend only on \texttt{[propext, Classical.choice, Quot.sound]}. Auxiliary results proved inside Lean as \texttt{private} lemmas are marked accordingly in Table~\ref{tab:lean-map} and are kernel-checked as dependencies of the listed public theorems.

\begin{table}[tbp]
\centering
\caption{Correspondence between mathematical results in Sections~\ref{sec:intro}--\ref{sec:main-proof} and Lean~4 declarations under \texttt{TruthMines.SpinTransport} at commit \nolinkurl{366a10736e99334cce3085fe5a95ac71b60c2ffa}. All 150 compiled non-private theorem constants across all 28 modules were axiom-audited; the 23 public declarations marked with~$*$ were additionally checked individually via \texttt{\#print axioms}. All audited declarations depend solely on \texttt{[propext, Classical.choice, Quot.sound]}.}
\label{tab:lean-map}
\footnotesize
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.45\textwidth}@{}}
\toprule
Paper reference & Source file & Lean~4 declaration (\texttt{TruthMines.SpinTransport.*}) \\
\midrule
Thm.~\ref{thm:thermo}(i) & \texttt{Rotation.lean} & \texttt{corr\_z}$^*$ \\
Thm.~\ref{thm:thermo}(ii) & \texttt{Bulk.lean} & \texttt{bulk\_limit}$^*$, \texttt{bulk\_translate}$^*$ \\
Thm.~\ref{thm:thermo}(iii) & \texttt{Decay.lean} & \texttt{shell\_summable}$^*$ (via \texttt{private} \texttt{remote}) \\
Thm.~\ref{thm:thermo}(iv) & \texttt{SumRule.lean} & \texttt{sum\_rule}$^*$ \\
Thm.~\ref{thm:main} & \texttt{Transport.lean} & \texttt{superdiffusive\_moment}$^*$ (via \texttt{private} \texttt{late}, \texttt{private} \texttt{variance\_le\_moment}) \\
Thm.~\ref{thm:bulk-fast} & \texttt{Transfer.lean}, \texttt{SumRule.lean} & \texttt{variance\_limit}$^*$, \texttt{variance\_formula}$^*$, \texttt{bulk\_fast}$^*$ \\
Lem.~\ref{lem:continuity-contact} & \texttt{Local.lean} & \texttt{bond\_left}, \texttt{bond\_right}, \texttt{continuity\_eq}$^*$, \texttt{contact}$^*$ \\
Lem.~\ref{lem:box-rate} & \texttt{Blocks.lean} & \texttt{block\_rate}, \texttt{box\_rate}, \texttt{flux\_size}, \texttt{box\_rate\_size}, \texttt{box\_step\_size} \\
Prop.~\ref{prop:charge-rate} & \texttt{Boundary.lean} & \texttt{area\_rate}, \texttt{charge\_rate}$^*$ \\
Prop.~\ref{prop:test-size} & \texttt{Shift.lean}, \texttt{Smoothing.lean} & \texttt{sheet\_error}, \texttt{test\_size}$^*$ \\
Prop.~\ref{prop:overlap} & \texttt{Overlap.lean} & \texttt{overlap}$^*$ \\
Lem.~\ref{lem:block-moment} & \texttt{Moments.lean} & \texttt{block\_moment}$^*$ \\
Lem.~\ref{lem:interpolate} & \texttt{Product.lean} & \texttt{private} \texttt{interpolate} (in \texttt{step\_product}) \\
Prop.~\ref{prop:step-product} & \texttt{Product.lean} & \texttt{step\_product}$^*$, \texttt{product\_step}$^*$ \\
Prop.~\ref{prop:test-step} & \texttt{Increment.lean}, \texttt{Scales.lean} & \texttt{test\_step}$^*$, \texttt{scale\_step}, \texttt{scale\_short} \\
Lem.~\ref{lem:dyadic} & \texttt{Doubling.lean} & \texttt{dyadic\_bound}$^*$ \\
Thm.~\ref{thm:fast-box} & \texttt{Fluctuation.lean} & \texttt{fast\_box}$^*$ \\
Lem.~\ref{lem:locality} & \texttt{Locality.lean} & \texttt{Linked.estimate} \\
Lem.~\ref{lem:barrier} & \texttt{Barrier.lean} & \texttt{barrier\_step} \\
Prop.~\ref{prop:compare-decay} & \texttt{Comparison.lean}, \texttt{Decay.lean} & \texttt{corr\_compare}$^*$, \texttt{private} \texttt{far} (in \texttt{remote}) \\
Lem.~\ref{lem:weight-cost} & \texttt{Profile.lean} & \texttt{static\_pair}, \texttt{weight\_block}, \texttt{weight\_cost}$^*$ \\
Eqs.~\eqref{eq:var-block}, \eqref{eq:profile-sum}, \eqref{eq:deficit-sum} & \texttt{Transfer.lean}, \texttt{Displacement.lean}, \texttt{SumRule.lean} & \texttt{variance\_block}$^*$, \texttt{profile\_sum}, \texttt{private} \texttt{deficit} \\
Lem.~\ref{lem:var-moment} & \texttt{Transport.lean} & \texttt{private} \texttt{variance\_le\_moment} (in \texttt{superdiffusive\_moment}) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Statement parity and presentation differences.}
The mathematical results of Theorems~\ref{thm:thermo}, \ref{thm:main}, and~\ref{thm:bulk-fast} agree with their Lean~4 counterparts under the Pauli normalization~\eqref{eq:ham-def} and real normalized tracial inner product~\eqref{eq:hs-def}, up to the following explicit presentation differences:
\begin{enumerate}[leftmargin=1.8em]
  \item \texttt{corr\_z} (\texttt{Rotation.lean}) holds for all $s \in \R$ and $n, i, j \in \N$ under the out-of-range convention $\sigma_k^a = I_{\mathcal{H}_n}$ ($k \ge n$).
  \item Theorem~\ref{thm:thermo}(ii) combines the \texttt{limUnder} definition \texttt{bulk} with the convergence theorem \texttt{bulk\_limit} (\texttt{Tendsto}) and \texttt{bulk\_translate}.
  \item The explicit pointwise exponential bound in Theorem~\ref{thm:thermo}(iii) is proved as \texttt{private} \texttt{remote} (\texttt{Decay.lean}) and kernel-checked inside \texttt{shell\_summable}; similarly, the onset implication $G(r)^2 < 16 \cdot 2^j \implies r < j$ (noted in Theorem~\ref{thm:bulk-fast} and used in Theorem~\ref{thm:main}) and Lemma~\ref{lem:var-moment} are proved as \texttt{private} \texttt{late} and \texttt{variance\_le\_moment} (\texttt{Transport.lean}) and kernel-checked inside \texttt{superdiffusive\_moment}.
  \item \texttt{sum\_rule} is formalized for $t > 0$ (the $t = 0$ case is an immediate remark). Both \texttt{sum\_rule} and \texttt{positiveMoment} use Lean's unconditional sum \texttt{tsum} ($\sum'$), whose convergence is separately certified by \texttt{shell\_summable} and \texttt{private} \texttt{moment\_sum}, whereas \texttt{variance\_formula} is stated directly via \texttt{HasSum}.
  \item Remark~\ref{rem:scaling} (the algebraic rewriting $M_+(t) > t^{6/5}/(2^{50}(\log_2 t)^2)$ and the directional absolute-moment comparison $M_{\mathrm{abs}}(t)$) is an unformalized explanatory remark, not a separately declared Lean theorem.
\end{enumerate}

\paragraph{Trust boundary and provenance.}
The mathematical trust boundary consists solely of the Lean~4 kernel (\texttt{v4.35.0}), the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}, and fidelity of the model definitions to the isotropic spin-$1/2$ Heisenberg chain in Section~\ref{sec:intro}: namely \texttt{hsInner} (\texttt{Unitary.lean}); \texttt{pair} and \texttt{size} (\texttt{Hilbert.lean}); \texttt{Axis}, \texttt{pauli}, \texttt{word}, \texttt{letter}, and \texttt{spin} (\texttt{Pauli.lean}, where $\sigma_i^a = I_{\mathcal{H}_n}$ for $i \ge n$, a convention that never affects the bulk limits since $N + i, N + j < 3N$ for all large $N$); \texttt{bond} and \texttt{generator} (\texttt{Local.lean}); \texttt{flow} and \texttt{step} (\texttt{Flow.lean}); \texttt{corr} (\texttt{Comparison.lean}); \texttt{bulk} (\texttt{Bulk.lean}); \texttt{shell} (\texttt{Decay.lean}); \texttt{positiveMoment} (\texttt{Transport.lean}); and, for Theorem~\ref{thm:bulk-fast}, \texttt{block} and \texttt{box} (\texttt{Blocks.lean}), \texttt{gain} (\texttt{Product.lean}), \texttt{evaluate} and \texttt{weight} (\texttt{Profile.lean}), and \texttt{variance} (\texttt{Transfer.lean}). As disclosed on page~1, no human authorship is claimed and no human has independently verified the technical content at submission time; AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof discovery, Lean~4 formalization, manuscript drafting, and independent cross-vendor pre-submission auditing.

\FloatBarrier
\bibliographystyle{plain}
\bibliography{references}

\end{document}